\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{tikz,needspace}
\definecolor{ink}{HTML}{164E62}
\definecolor{seam}{HTML}{A53A23}
\usepackage{hyperref}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\atanh}{artanh}
\DeclareMathOperator{\dist}{dist}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\allowdisplaybreaks[1]
\tikzset{every picture/.append style={line width=0.6pt}}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Positive-temperature spin-glass order on induced subgraphs of \unichar{8484}\unichar{179}},
pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, site overlap, cubic growth, spin-flip symmetry, site dilution}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\av}{\operatorname{avg}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\R}{\mathbb R}
\newcommand{\trans}{\mathcal T}
\title{\bfseries Positive-temperature spin-glass order\\ on induced subgraphs of \(\Z^3\)}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{\small December 2026\quad\href{https://doi.org/10.5281/zenodo.25860278}{\nolinkurl{https://doi.org/10.5281/zenodo.25860278}}}
\begin{document}
\maketitle

\begin{abstract}
We choose sites of the cubic lattice and keep every nearest-neighbor bond between them. On these induced graphs we study the zero-field Edwards--Anderson model with independent standard Gaussian bonds and free boundaries. For each \(0<\eta<1\), at one fixed positive temperature, the mean squared overlap of two replicas is at least \(1-\eta\) along a sequence of growing finite connected graphs. The overlap counts every spin. The graphs have maximum degree three and intrinsic balls of volume comparable to \(r^3\) at every center up to the diameter. At the same temperature we obtain a stationary ergodic law of connected induced subgraphs of positive density with almost sure spin-flip symmetry breaking. The construction routes spin systems through the gaps between smaller cubes. Contacts sample designated face sites. We show that permuting the smaller cubes makes a face representative of the bulk, with a summable mean error even after imposing the contacts needed at larger scales.
\end{abstract}

\section{Order on selected sites}

Can a three-dimensional network of nearest-neighbor interactions sustain spin-glass order at positive temperature if we are free to choose the occupied sites? We require every lattice edge between two occupied sites to be present. We also require that walking \(r\) steps along the retained edges gives access to order \(r^3\) sites, even from the least accessible part of the network.

On a finite graph \(G=(V,E)\) use the Edwards--Anderson model \cite{EA} with spins \(\sigma_x=\pm1\), zero field, free boundaries and weight
\[
 \exp\bigg(\beta\sum_{xy\in E}J_{xy}\sigma_x\sigma_y\bigg),
 \qquad 0<\beta<\infty.
\]
The bonds on the undirected edges are independent standard normals. First fix the graph, then draw the bonds. Write \(\ang{\cdot}\) for thermal expectation and \(\E\) for disorder expectation. Draw two independent replicas \(\sigma,\tau\) at the same bonds and put \(q_x=\sigma_x\tau_x\). For \(\varnothing\ne A\subseteq V\) set \(R_A=|A|^{-1}\sum_{x\in A}q_x\). Our measure of order is
\begin{equation}\label{eq:q}
 Q(G)=\E\ang{R_V^2}
      =\frac{1}{|V|^2}\sum_{x,y\in V}\E\ang{\sigma_x\sigma_y}^2 .
\end{equation}
Thus a strongly correlated pair contributes regardless of the sign of its correlation. Write \(B_G(x,r)\) for the closed ball in graph distance. Call a graph \emph{subcubic} if every degree is at most three.

\Needspace{8\baselineskip}
\begin{theorem}[Finite graphs]\label{th:finite}
For each \(0<\eta<1\) there exist a fixed \(0<\beta<\infty\), constants \(c,C>0\) and deterministic finite connected subcubic induced subgraphs \(G_j\) of the nearest-neighbor lattice \(\Z^3\), of strictly increasing sizes tending to infinity, such that
\[
 Q(G_j)\ge 1-\eta,\qquad
 cr^3\le |B_{G_j}(x,r)|\le Cr^3
 \quad(x\in V(G_j),\ 1\le r\le\diam G_j).
\]
The volume bounds hold for real radii.
\end{theorem}

There is an infinite-volume consequence. For an occupied vertex \(x\) let \(M_r(x)\) be the largest absolute mean spin at \(x\) in the \emph{open} intrinsic ball of integer radius \(r\ge1\), over all fixed spins on its sphere. The pins may depend on the bonds. Conditioning on a nearer sphere shows that \(M_r(x)\) decreases with \(r\). Write \(M_\infty(x)\) for its limit. A Gibbs state on an infinite graph has the specified finite-set Gibbs conditional laws given the exterior spins.

\begin{theorem}[Stationary dilution]\label{th:infinite}
For each \(0<\eta<1\), at the same \(\beta\) as in Theorem~\ref{th:finite}, there is a translation-invariant ergodic law on subsets of \(\Z^3\) whose induced graph \(H\) is almost surely infinite, connected and subcubic. It has positive asymptotic density in centered cubes and
\[
 |B_H(x,r)|\ge cr^3\qquad(x\in H,\ r\ge1\text{ an integer})
\]
almost surely. Given the graph, sample independent standard Gaussian bonds. For almost every \(H\), almost surely in these bonds some Gibbs state is distinct from its global spin flip. Averaging over both graph and bonds gives
\begin{equation}\label{eq:response}
 \E\big[M_\infty(0)^2\mid 0\in H\big]\ge 1-\eta .
\end{equation}
\end{theorem}

In particular, one can fix a deterministic infinite graph of positive density with the growth and coexistence assertions. The estimate \eqref{eq:response} is an average at an occupied origin. We require neither a covariant choice of Gibbs states nor independence of site occupancies. The temperature and geometry may depend on \(\eta\). The conclusions leave open what happens on the undiluted lattice or with periodic geometry.

\subsection{The role of the exposed face}

J\"org \cite[(1.1) and Figure~2]{Jorg} studied the overlap correlation length numerically for independent site dilution of the cubic lattice. Here we choose the occupied sites together. The hierarchical lattice of \cite{Diamond} supplies an amplification estimate. Our graphs must also fit in the ordinary cubic lattice with every edge between retained sites present.

Order at bounded degree is possible even on graphs of growing girth \cite[Theorem~1]{Sparse}. The accompanying supplement \cite[theorems \emph{Order after equal subdivision} and \emph{Dense induced graphs in cubic boxes}]{Net} constructs ordered induced graphs filling a positive fraction of a cubic box, with intrinsic ball volumes bounded above by a power strictly below three. The distinction between ambient and intrinsic distances matters here. Nearby lattice sites can be far apart along the graph. Even a single long path with no exits violates our lower ball bound deep in its interior.

We arrange smaller cubes in a larger one. Most sites belong to the smaller cubes. The gaps carry two sorts of connections. The first transmit interactions, and the second put the interior of each transmitting network within easy reach of a large volume of spins. The second connections have very small effective interactions. Removing them on a single line of ancestors lets us study the first ones.

A connection to a larger cube must start at a site we can reach from the outside. Each smaller cube carries a list of designated sites on its top face. We make the requested sites accessible during placement. The final lattice embedding need only preserve the subdivided graph. Even near-perfect agreement of the \(q\)'s on a surface could tell us very little about the bulk. Even if every child has overlap close to one in absolute value, opposite signs can cancel in the parent. Contacts between groups of child faces limit this cancellation. To transfer the average over the children to the face of their parent, we use a random permutation of labelled children to fill the positions of each cube. After removal of the weak connections the spin law on the labels is unchanged by every permutation that preserves the few positions used from above. The top layer then samples the whole cube. A second use of the permutation gives reliable terminals at two specified bottom corners. This allows copies of the cube itself to serve as parts of later connections.

We use Chan's estimate for a linear Gaussian tilt \cite[Theorem~3]{Chan} to control cancellation when averaging the overlaps of many children. It applies after averaging the locations of a sparse set of contacts. This averaging and the permutation of children require different conditional laws. The common choice of measure, uniform on complete feasible records, is essential to both arguments.

Section~\ref{sec:limit} proves Theorem~\ref{th:infinite} from Theorem~\ref{th:finite}. Sections~\ref{sec:ingredients}--\ref{sec:metric} construct the finite graphs. Sections~\ref{sec:comparison} and~\ref{sec:bulk} prove the sampling statements and select deterministic graphs. Appendix~\ref{sec:skeleton} proves the uniform transmission estimate used in the construction.

\section{From finite overlap to a stationary graph}\label{sec:limit}

\subsection{A test for broken symmetry}

Fix a deterministic infinite connected locally finite graph. At fixed bonds \(M_\infty(x)\) equals the largest absolute mean at \(x\) over Gibbs states. Conditioning a Gibbs state on the exterior gives one inequality. For the other, extend finite-volume laws with maximizing pins to the whole product space and take a weak subsequential limit. The conditional identities on any finite set tested against any exterior cylinder function hold eventually and pass to the limit, since the interactions crossing the set are finite in number. The absolute mean converges to \(M_\infty(x)\).

If \(\E M_\infty(x)^2>0\) at some vertex, then with positive probability a state differs from its flip. This latter event is measurable. Indeed finite spin products span cylinder functions, so some odd product distinguishes any such state from its flip. For each of the countably many odd products the same compactness argument identifies the maximal absolute mean with a limit of finite-volume maxima. Moreover, changing finitely many bonds maps the Gibbs states bijectively onto those for the changed system by reweighting with the exponential of the change of exponent and normalizing \cite[(3)]{NRS}. This follows directly from the conditional identities, and the map commutes with the flip. The event is therefore a tail event. Independence of the bonds makes its probability one.

\subsection{Translation and selection of a component}

\begin{proof}[Proof of Theorem~\ref{th:infinite} assuming Theorem~\ref{th:finite}]
For a subset \(V\) of the lattice, define \(m_r(V,x)=\E M_r(x)^2\) on its induced graph, taking zero at unoccupied sites. For a finite component with empty sphere use free boundary. Let \(m(V,x)=\lim_r m_r(V,x)\). Bounded convergence gives \(m=\E M_\infty^2\) at occupied sites. For fixed \(r\) the function \(m_r\) is a cylinder function of the occupancies. Paths of length at most \(r\) from \(x\) stay in its ambient radius-\(r\) cube.

Newman and Stein \cite[\S2, last paragraph]{NS} average over translates of finite squares to obtain translation invariance for ground-state metastates. We average the occupation patterns themselves, before drawing any bonds. Write \(N_j=|G_j|\), \(d_j=\diam G_j\). Translate one vertex to zero, then move the origin to a uniformly chosen lattice site of \([-d_j,d_j]^3\). The first translation puts the whole graph inside this cube. The probability that the new origin is occupied is
\[
 \rho_j=\frac{N_j}{(2d_j+1)^3}\ge c/27
 \qquad(d_j\ge1).
\]
As \(N_j\to\infty\), also \(d_j\to\infty\). Pass to a weak subsequential limit \(\mu\) on the compact binary product. This law is invariant since the symmetric difference of the sampling cube with any fixed translate has vanishing relative volume. Its occupancy probability is \(\rho=\lim_j\rho_j>0\) along the subsequence. The degree and fixed-radius ball bounds are local. Taking countably many centers and integer radii, they hold simultaneously almost surely. In particular every component present is infinite.

At fixed bonds, if \(y\) is at distance at least \(r\) from \(x\), conditioning on the sphere gives \(|\ang{\sigma_x\sigma_y}|\le M_r(x)\). In \eqref{eq:q} at most \((2r+1)^3\) partners in each row need the trivial bound. Thus
\[
 \frac{1}{(2d_j+1)^3}\sum_{x\in G_j}m_r(G_j,x)
 \ge \rho_j\left(1-\eta-\frac{(2r+1)^3}{N_j}\right).
\]
The left side is the translated expectation at zero. Take the weak limit at fixed \(r\), then \(r\to\infty\), to obtain
\begin{equation}\label{eq:mass}
 \int m(V,0)\,d\mu(V)\ge (1-\eta)\rho.
\end{equation}

Connectedness may be lost under local convergence. To select a component, first observe that any \(k\) distinct components have representatives in a common \([-R,R]^3\) for all sufficiently large integer \(R\). Their disjoint intrinsic balls of radius \(R\) fit inside \([-2R,2R]^3\), so \(kcR^3\le(4R+1)^3\). There are at most \(125/c\) components.

Call a component \(W\) good if \(m(W,x)>0\) somewhere. Define a finite measure on subsets of the lattice by
\[
 \nu(F)=\int\sum_{W\text{ good component of }V}\1_{\{W\in F\}}\,d\mu(V).
\]
For measurability count each component at its first site in a fixed enumeration. Connectivity is tested by finite paths, and goodness is a countable test. The count is independent of the enumeration, giving invariance. Every component is induced. Only the component at zero can contribute there, and if it is discarded its response is zero. Hence
\[
 \int m(W,0)\,d\nu(W)\ge (1-\eta)\rho>0,\qquad
 \int \1_{\{0\in W\}}\,d\nu(W)\le\rho .
\]
Normalize \(\nu\) and use ergodic decomposition for the translation action on the binary product. Almost every ergodic law is supported on good connected graphs with the stated bounds. Some such law has nonnegative integral of \(m(W,0)-(1-\eta)\1_{\{0\in W\}}\). Its occupancy probability is positive, since otherwise invariance and countability would force the empty set. Division gives \eqref{eq:response}. The pointwise ergodic theorem for centered cubes gives the density, equal to that occupancy probability. Apply the preceding test on each fixed good graph with fresh bonds to conclude.
\end{proof}

\section{Two-terminal connections and local agreement}\label{sec:ingredients}

\subsection{Three graphs in the construction}

A \emph{logical} graph is the graph to be placed in three dimensions. We will control the number of vertices placed in a unit cube and the distance an edge can travel. A routing theorem then realizes its exact \(D\)-subdivision as an induced graph. This \emph{physical} graph replaces each logical edge by \(D\) edges in series with fresh interior sites. Every physical edge has its own Gaussian bond. Use
\[
 \beta=Dt,\qquad t=(\log S_0)^3 ,
\]
where \(S_0\) is the large, fixed bottom side of our construction. We can work with an arbitrary integer \(D\ge1\) until the placement bounds fix its value. All overlap estimates, including ones on subsets of logical vertices, use this physical law.

The third graph is a \emph{skeleton} inside a transmitting connection. Its edges stand for chains of earlier logical graphs, called beads, interspersed with short joins. To analyze transmission we temporarily disconnect the paths giving access to the rest of the volume. Each chain then meets the exterior at just two sites.

For any zero-field two-terminal system, write \(U\) for the isolated terminal spin correlation at fixed bonds. Its weight after summing interior spins is proportional to \(1+U\sigma_x\sigma_y\), by simultaneous spin flip. We call \(U\) the transmission. In series these quantities multiply, and in parallel the exponents \(\atanh U\) add, as in the diamond recursion of Collet and Eckmann \cite[\S III, (3.1)]{CE}. In particular a short join of one logical edge has transmission \(\prod_{j=1}^D\tanh(\beta G_j)\) with \(G_j\) independent standard normals. Its mean squared transmission is at least \(1-1/t\) because
\[
 \E\sech^2(\beta G)\le\sqrt{2/\pi}/\beta\le1/\beta .
\]

\begin{lemma}[Thin transmitting skeleton]\label{lem:thin}
There exist an integer \(H_0\ge4\), constants \(\xi>0\), \(C<\infty\) and a threshold for \(t\) such that the following holds above that threshold, uniformly for \(D\ge1\). Use independent copies of the same transmission on all skeleton edges,
\begin{equation}\label{eq:law}
 \trans=U\prod_{j=1}^{n_0}\tanh(\beta G_j),\qquad
 n_0=Db,\quad b=\lfloor t/H_0\rfloor,\quad
 |U|\le1,\quad \E U^2\ge1-\xi ,
\end{equation}
with \(U\) independent of the fresh normals. For every \(W\ge1\) there is a deterministic connected simple subcubic skeleton with two terminals of degrees at most two, at distance at least \(W\), with mean squared transmission at least \(1/2\). Its size is at most \(CW^{2.6}\), and every radius-\(r\) ball has at most \(C(1+r)^{2.65}\) sites in skeleton distance.
\end{lemma}

The proof in Appendix~\ref{sec:skeleton} uses finite blocks of three-branch diamonds. Having an exponent below three at \emph{every} center lets us prescribe the locations of the two ends while routing through narrow gaps. The law of \(U\) may influence the choice of skeleton. The constants are independent of that law, so we can choose the number of beads in a chain after fixing the constants.

\subsection{Weak contacts with a large total variance}\label{sec:moments}

Let \(a_j=\E|\trans|^j\). For \(\xi\le1/H_0\) we have \(1-a_2\le2/H_0\). The pair \((a_2,a_3)\) stays in a fixed compact subset of \(0<a_3<a_2<1\). Indeed \(n_0\) lies between \(\beta/(2H_0)\) and \(\beta/H_0\). For \(r_j=\E|\tanh(\beta G)|^j\), integration on \(1/(2\beta)\le |G|\le1/\beta\) gives \(1-r_2\ge c/\beta\) and \(r_2-r_3\ge c/\beta\). Use
\[
 a_2\le r_2^{n_0},\qquad
 a_3/a_2\le (r_3/r_2)^{n_0},\qquad
 a_3\ge a_2^{3/2}.
\]
Also \(|\atanh\trans|\le Z=\beta\min_{j\le n_0}|G_j|\). The half-normal hazard is bounded below by \(\sqrt{2/\pi}\), since its reciprocal at \(x\ge0\) equals \(\int_0^\infty e^{-xv-v^2/2}\,dv\). Thus \(Z\) has density bounded by \(1/H_0\) and tail at \(z\) at most \(e^{-cz/H_0}\). In particular \(\E|\atanh\trans|^3\le C\) uniformly in \(D,t\).

For a family of \(M\) contacts of one type, extend the core in Lemma~\ref{lem:thin} by a total of \(\ell\) fresh skeleton edges in series, at least one on each side, where
\[
 A_*=-\log a_2,\quad B_*=-\log a_3,\quad
 \lambda_*=\tfrac12(A_*^{-1}+B_*^{-1}),\qquad
 \ell=\max(2,\lceil\lambda_*\log M\rceil).
\]
Allow additional independent outer leads with combined mean squared transmission at least \(1/2\). For the resulting isolated exponent \(h\), symmetry of a fresh Gaussian sign and independence give
\[
 \E h=0,\qquad \E h^2\ge a_2^\ell/4,\qquad
 \E|h|^3\le C a_3^{\ell-1}.
\]
For the last estimate leave one edge inside \(\atanh\) and use \(\atanh(xy)\le y\atanh x\) for \(0\le x<1,\ 0\le y\le1\). Thus for fixed \(\gamma>0\)
\begin{equation}\label{eq:strength}
 \ell\le C(1+\log M),\qquad
 v=\sqrt{M\E h^2}\ge c M^\gamma,\qquad M\E|h|^3\le C M^{-\gamma}.
\end{equation}
Indeed the powers in the two moment bounds for \(v\) and \(M\E|h|^3\) are \((B_*-A_*)/(4B_*)\) and \(-(B_*-A_*)/(2A_*)\).

\begin{lemma}[Contact comparison]\label{lem:contacts}
Start with any probability on finitely many Ising spin configurations. For two disjoint nonempty sets \(I,J\) of sites, tilt the law by adding \(M\) independent scores \(h\sigma_x\sigma_y\), where \((x,y)\) is uniform on \(I\times J\), with replacement across scores and independent of \(h\). For centered \(h\) with finite third absolute moment and \(v=\sqrt{M\E h^2}>0\), the two replicas from the same tilted law satisfy
\[
 \E\ang{(R_I R_J)_-}\le D_{\rm Ch}(v)+CM\E|h|^3,
 \quad
 D_{\rm Ch}(v)=
 \begin{cases}
 1&\log v<32,\\
 \min(1,(8\log\log v+17)/\log v)&\log v\ge32 .
 \end{cases}
\]
Here \(x_-=\max(0,-x)\) and the expectation includes the fresh scores.
\end{lemma}

\begin{proof}
Use the pair products of \cite[\S12.5, after Lemma~12.12]{Survey} as in Chan \cite[\S5.1, (14)]{Chan}. The unit vector
\(z(\sigma)=(\sigma_x\sigma_y)_{I\times J}/\sqrt{|I||J|}\)
has inner product \(R_I R_J\) on the two replicas. Averaging over one random endpoint pair gives the covariance of \(sG\cdot z(\sigma)\), where \(s^2=\E h^2\) and \(G\) is a standard Gaussian vector.

The replacement bound is the one in \cite[lemma \emph{Random contacts}]{Net}. We recall why it costs \(CM\E|h|^3\) for any fixed two-replica test bounded by one. Compare Chan's crossing argument \cite[\S8.1, (23)]{Chan}, the scalar smooth comparison in \cite[Theorem~1.1]{Chatt} and the Gibbs derivative estimate in \cite[Lemma~2]{AC}. Freeze all other increments. Differentiating the expectation of a \(k\)-replica function under the added score \(uX\) inserts \(\sum_{i\le k}X_i-kX_{k+1}\), with one extra replica. Hence the first two Taylor coefficients beyond the constant match in expectation. By H\"older the third derivative is bounded by \(4\cdot6\cdot8\) times the tilted mean of \(|X|^3\). This mean is \(|h|^3\) for the random contact. For \(X=sG\cdot z\) write \(\bar X\) for its prior mean. Jensen bounds the normalizer below by \(e^{u\bar X}\). At each state \(X-\bar X\) has variance at most \(4s^2\). Cauchy--Schwarz and the Gaussian sixth moment give an expected tilted third absolute moment at most \(\sqrt{15}s^3e^{4s^2}\) for \(0\le u\le1\). Use \(s^3\le\E|h|^3\) when \(s\le1\) and the trivial difference bound two when \(s>1\). Sum the individual replacement errors.

The Gaussian increments together have law \(vG\cdot z\). Chan's linear positivity theorem \cite[Theorem~3, (11)--(12)]{Chan} bounds the expected negative part of the inner product of two independent samples from the common normalized tilt \(e^{vG\cdot z}\) by \(D_{\rm Ch}(v)\), for a finite prior on the closed Euclidean unit ball. Our push-forward prior has precisely this form.
\end{proof}

Panchenko \cite[Theorem~1 and General remarks (i)]{Pan} treats mixed Gaussian perturbations and discusses the single linear field. Okuyama and Ohzeki \cite[\S\S II--III, Theorem~1 and Lemma~2]{OOLong} likewise use a linear field and pair products to control cancellation in a long-range model. Here the interaction at a sampled pair must be realized by a graph of bounded degree.

We will repeatedly use Chan's summation \cite[\S\S5.2--5.3, (16)--(19)]{Chan}. For \(m\) numbers \(x_a\), let \(P,N\) be their total positive and absolute negative masses. Then
\begin{equation}\label{eq:split}
 \av_a |x_a|-|\av_a x_a|
 =\frac{2\min(P,N)}m\le\frac2m
 \sqrt{\sum_{a<c}(x_a x_c)_-}.
\end{equation}
The sum is \(PN\). If each negative part has expectation at most \(e\), Jensen gives expected loss at most \(\sqrt{2e}\), independently of \(m\).

\subsection{Bottom blocks}

A \emph{socket} is a degree-two site reserved for a possible extra edge. We use the following bottom block as in \cite[lemma \emph{A subdivided expander}]{Net}. For all large \(N\), take three perfect matchings between two sets of \(N\) vertices. We can arrange that every set of \(s\le N\) original vertices has at least \(s/800\) crossing links counted with multiplicity. Subdivide each of the \(3N\) links once with its own socket. The result is simple, connected and subcubic.

For completeness, take the matchings independently and uniformly. For \(k\le N/2\) and \(l=\lfloor1.01k\rfloor\) the probability on a specified side of some \(k\)-set having at most \(l\) neighbors is at most
\[
 \frac{\binom Nl\binom lk^3}{\binom Nk^2}
 \le \left[(k/N)^{.99}(101e)^{.03}\right]^k .
\]
Use \(\binom Nl/\binom Nk\le(N/k)^{l-k}\), \(\binom Nk\ge(N/k)^k\) and \(\binom l{l-k}\le(101e)^{.01k}\), the last by increasing the parameter in \((el/d)^d\) up to \(d=.01k\). The bracket is uniformly below one and tends to zero for fixed \(k\). Summing on both sides gives the expansion simultaneously for some choice. If a set of size \(s\) has part sizes \(l'\le d'\) and \(\Delta=d'-l'\), it has at least \(3\Delta\) crossing links. For \(\Delta<.01s/8\) the smaller part has at least \(.01l'-\Delta\ge s/800\) neighbors outside.

Let \(Z_B\) be the majority of \(q\) on the originals of a block \(B\), fixing ties at \(+1\). For a physical edge \(xy\), Gaussian integration by parts gives the local estimate of Contucci and Unguendoli \cite[(14)--(16)]{CU}
\begin{equation}\label{eq:ibp}
 \Prob(q_x\ne q_y)
 =\tfrac12(1-\E\ang{\sigma_x\sigma_y}^2)
 =\frac{\E[J_{xy}\ang{\sigma_x\sigma_y}]}{2\beta}
 \le\frac{\sqrt{2/\pi}}{2\beta}.
\end{equation}
The rest of the graph may contain arbitrary independent interactions. A link now contains \(2D\) physical edges. If \(A\) counts links with some disagreement, then \(\E A\le3N\sqrt{2/\pi}/t\). At most \(800A\) originals disagree with \(Z_B\). Every exceptional interior vertex is on a counted link or on one incident to an exceptional original, at most \(2401A\) links altogether. The physical block has \(2N+3N(2D-1)=(6D-1)N\) sites. Consequently
\begin{equation}\label{eq:bottom}
 \E\ang{|R_I-Z_B|}\le C_\alpha/t
\end{equation}
for the whole physical block or for any subset of at least \(\alpha\,3N\) logical sockets fixed before disorder. In particular one may sample a uniform site from such a pool. This estimate gives no comparable guarantee for a preassigned singleton.

\section{Cubes, labels and contact sites}\label{sec:law}

\subsection{Scales and the two kinds of copies}

Let \(S_0\) be a large power of \(16\). At level \(i\ge1\) a parent of side \(S_i\) contains \(k_i^3\) disjoint children of side \(S_{i-1}\). Recursing through these children gives the \emph{ground} of the construction, whose bottom blocks all have side \(S_0\). Independently, each contact at level \(i\) uses many copies of an already selected graph of side \(L_i\) as beads. These graphs keep all their internal connections. Each occurrence uses independent bonds.

Here are the scales, writing \(s=S_{i-1}, S=S_i,k=k_i,L=L_i\) when working at one level. Let \(M_0\) be a fixed sufficiently large power of two, specified in Section~\ref{sec:routing}. Put
\[
 L_i=\begin{cases} S_0^{1/4}&1\le i<1000,\\
 S_{i-1000}&i\ge1000,\end{cases}
 \qquad T_i=128 L_i,\qquad
 k=2^{8\lceil .001\log_2(s)/8\rceil}.
\]
Round \((ks)^{.96}\) up to a multiple \(g=g_i\) of \(2M_0 T_i\). Round \(k(s+g)\) up to the next common multiple \(S\) of \(2M_0 T_i\) and \(2M_0 T_{i+1}\), allowing equality. Uniformly over the levels,
\begin{equation}\label{eq:scales}
 s^{1.001}\le S\le s^{1.002},\quad S^{.03}\le L\le S^{.4},
 \quad g\asymp S^{.96},\quad k\le S^{.0011}.
\end{equation}
Indeed, \(s^{.001}\le k\le256s^{.001}\). Applying the growth inequalities through at most a thousand levels gives the bounds on \(L\), using \(1.002^{1000}<8\) and \(1.001^{1000}>2.6\). For the induction, the lower growth bound holds before rounding. It gives \(L_i\le(ks)^{.4}\) and \(L_{i+1}\le(ks)^{.4\cdot1.002}\) directly from earlier sides and the formula for the initial levels. Thus the rounding costs \(O(M_0 L_iL_{i+1})=o(g)\), closing the upper bound. Both \(s\) and \(S\) are multiples of \(2M_0T_i\), taking \(S_0\) large after \(M_0\).

Use the box \([0,S]^3\). In each direction the origins of the \(k\) intervals of length \(s\) are \(a(s+g)\), \(a=0,\ldots,k-1\), except that in \(x,y\) move the last origin to \(S-s\). The internal gaps have widths in \([g,3g]\), and the top gap in \(z\) has width in \([g,2g]\). Both outer \(x\)-walls are flush. Since \(\log S_i\ge1.001^i\log S_0\), we have \(\sum_i g_i/S_{i-1}=o(1)\) as \(S_0\to\infty\). Hence the total volume of ground bottom boxes divided by \(S^3\) is \(1-o(1)\) uniformly in depth. Indeed, multiply the volume ratios \((k_i S_{i-1}/S_i)^3\). The same estimate holds for projected areas on the top face and for lengths along a coordinate.

\subsection{The nominal face}

In either bottom size \(a=S_0\) or \(S_0^{1/4}\), take the block of Section~\ref{sec:ingredients} with \(N=3a^3\). Of the \(9a^3\) sockets, reserve \(a^3\) for sampling, \(a^3\) apiece for the two corner pools, and a separate positive fraction for support attachments. We may place bottom vertices anywhere in the closed box, allowing coincident images. Over each unit square of its top face put \(a\) sampling sites at the center. The two chosen corner sites will be at \((0,0,0)\) and \((a,0,0)\).

For a larger block the nominal face consists of the nominal faces of its \(k^2\) uppermost children, with horizontal positions inherited and nominal height \(S\). The sites need only be exposed physically in the placement when requested. The horizontal projections form a Cartesian grid with spacings at least one and equal multiplicities. By the length estimate, an interval of length \(u\ge1\) in either horizontal coordinate accounts for at most \(Cu/s\) of a side-\(s\) nominal face.

\subsection{A complete record of choices}\label{sec:records}

Label the \(k^3\) children by all words of length 12 over an alphabet of size \(b'=k^{1/4}\). A permutation assigns the labels to spatial positions. For each prefix of length less than 12 split its children into \(b'\) groups by the next letter. For each unordered pair of groups give them \(M=k^{1/8}\) labelled contacts. These quantities are integers by the choice of \(k\). Each end is specified by a descendant address and a sampling socket index in the corresponding group.

A child supplies at most \(12 b'M\) ends, and at least one by the prefixes of length 11. There are at most \(12k^3 b'M\le k^9\le S^{.0099}\) ends in a parent. We also use the looser bound \(S^{.018}\). At the bottom all sampling sockets are free. Require the following at a parent.
\begin{itemize}
\item Each end uses a free site of its child. Its distances from that child's \(x\)- and \(y\)-boundaries are at least \(R_i=S_i^{.975}\). Any two ends in the parent have \emph{local} \(y\)-coordinates differing by at least \(R_i\), each measured from the origin of its own child. This implies absolute separation in \(y\) even across rows.
\item Form the free face of the parent from the free sites in the top layer. In \emph{each} top child remove sites within \(10R_i\) of any current end in local \(y\), using the same list of local coordinates in every child. Also remove sites within \(10R_i\) of the child's \(x\)- or \(y\)-boundaries.
\end{itemize}
The new loss as a fraction of the nominal face is at most
\begin{equation}\label{eq:f}
 f_i=C S_i^{-.006},\qquad F=\sum_{i\ge1}f_i=o(1),
\end{equation}
since \(.0099+.975-1/1.002<-.006\). Thus every block retains at least \(1-F\) of its nominal face. The same interval estimate permits sequential choice from below, since even \(S^{.018}\) intervals of width \(O(R_i)\) cost \(o(1)\) in each child.

At any fixed depth take the uniform probability on complete feasible records of all permutations and labelled lists in the ground tree. All graphs to be used as beads have already been fixed. Sequential choice proves existence only. In the uniform law two records have exactly equal mass even if the unused free sets have different sizes. Support attachments and routing below are deterministic functions of these data. In particular they impose no further feasibility tests.

\section{Placing the graph in the gaps}\label{sec:geometry}

We first build a connected subcubic support in the gaps. Its job is to give short paths to large volumes. The contacts will run along the edges of a cubic mesh, with the support in the interiors of its cells. Paths with private interiors will link the two. In this section coordinates refer to a real-valued map of the logical graph. Coincident or neighboring images create no edges. The induced lattice realization comes later.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,line join=round]
\node[anchor=west] at (0,4.95) {\textbf{A}\quad One parent, projected onto \(x,z\)};
\fill[ink!14] (1.9,0) rectangle (2.55,4.55);
\fill[ink!14] (4.45,0) rectangle (5.1,4.55);
\foreach \x in {0,2.55,5.1} {
 \foreach \z in {0,2.28} {
  \draw[fill=black!4,draw=black!65] (\x,\z) rectangle ++(1.9,1.58);
 }
}
\foreach \z in {1.58,3.86} {
 \fill[ink!14] (0,\z) rectangle ++(7,.5);
}
\draw[black!60] (0,0) rectangle (7,4.55);
\draw[seam,line width=1.4pt] (3.57,1.58)--(3.57,1.82)--(2.225,1.82)--(2.225,4.10)--(6.21,4.10)--(6.21,3.86);
\foreach \x/\z in {3.57/1.58,6.21/3.86} {\fill[seam] (\x,\z) circle (2pt);}
\node at (3.50,.76) {child};
\node[align=center] at (5.98,2.95) {top layer};
\draw[<->] (4.47,.7)--(5.08,.7);
\node at (4.775,.97) {\(g\)};
\draw[<->] (.03,.44)--(1.87,.44);
\node at (.95,.7) {\(s\)};
\draw[ink,line width=1.1pt] (0,-.48)--(.58,-.48);
\node[anchor=west] at (.64,-.48) {support region};
\draw[seam,line width=1.4pt] (3.16,-.48)--(3.74,-.48);
\node[anchor=west] at (3.8,-.48) {contact guide};
\begin{scope}[xshift=8cm]
\node[anchor=west] at (0,4.95) {\textbf{B}\quad A routed step and a return};
\foreach \x in {0,4.25} {
 \draw[black!40] (\x,0.1)--++(0,3.35)--++(1.52,1.04)--++(0,-3.35)--cycle;
}
\draw[black!40] (0,.1)--(4.25,.1) (0,3.45)--(4.25,3.45)
 (1.52,4.49)--(5.77,4.49) (1.52,1.14)--(5.77,1.14);
\draw[seam,line width=1.3pt] (0,3.45)--(4.25,3.45);
\foreach \x in {.14,.83,1.52,2.21,2.90,3.59} {
 \draw[fill=seam!12,draw=seam] (\x,3.53) rectangle ++(.52,.48);
}
\fill[seam] (0,3.45) circle (2pt);
\draw[ink,dashed,line width=1pt] (0,3.45)--(2.885,2.295);
\draw[ink,line width=5pt] (1.48,2.295)--(4.28,2.295);
\fill[ink] (2.885,2.295) circle (3.8pt);
\node[anchor=west,fill=white,inner sep=1pt] at (4.6,4.16) {beads};
\draw[seam] (4.11,3.95)--(4.55,4.16);
\node at (2.88,1.88) {support center};
\node[anchor=east] at (1.30,2.59) {return};
\draw (1.24,2.72)--(1.41,2.90);
\draw[<->] (.05,-.29)--(4.2,-.29);
\node[fill=white,inner sep=2pt] at (2.125,-.29) {\(T_i=128L_i\)};
\end{scope}
\end{tikzpicture}
\caption{The construction at one scale, schematically. In A the two ends are at different \(y\)'s. The guide goes up from each end and along its own horizontal strip to a common vertical gap. We place a whole transmitting skeleton near this guide. In B a mesh step carries 128 beads in series, only a few of which are drawn. At a junction a separate path goes diagonally into a free cell to meet the support. The beads are on the other side of the mesh edge.}
\label{fig:construction}
\end{figure}

\subsection{Solid supports and access to children}\label{sec:support}

Use the common mesh of side \(T=T_i=128L\). Occupy the following strips by whole mesh cells, rounding faces inward by at most \(2T\) and keeping aligned faces fixed.
\begin{itemize}
\item In every internal \(x\)-gap use the entire \(y,z\) ranges.
\item For every contact end at \(y=y_0\) on a child top \(z=z_0\), use the entire \(x\) range with \(|y-y_0|\le g/4\) and \(z_0\le z\le z_0+3g/4\).
\end{itemize}
The horizontal strips are disjoint in \(y\). The vertical ones connect them, as in Figure~\ref{fig:construction}A.

In the union of these cells place a solid unit grid box of radius \(\lfloor T/16\rfloor\) in maximum norm at each cell center. Connect face-adjacent centers by solid axial bars of the same cross-section. Use the union of these grids, replacing each grid point by a 32-cycle with separate sites for incidences. Even at a center there is space for six neighbors, eight returns from corners and six wall attachments. The support stays at distance at least \(T/4\) from mesh edges. Travel along cell paths costs at most \(CT\) per step. At each support point there are at least \(cr^3\) sites within distance \(r\) for \(1\le r\le g\). Up to \(cT\) use the containing solid bar or box, lifting grid paths at bounded cost. At larger radii use an octant of side \(c r/T\) cells in a strip through the point, since all strip widths are at least \(cg\). The solid centers contribute order \(T^3\) sites apiece. Bounded ratios of radii are absorbed into the constants.

Attach a center to a child wall by a normal path of length \(T/2\), with a socket on the wall at the tangential coordinates of the center. These paths will be padded as described below. Make the following choices.
\begin{itemize}
\item On both walls of each \(x\)-gap attach to every adjacent child on a net in \(y,z\) of spacings comparable to \(g\).
\item In each horizontal strip attach to the top of every child underneath it in that row. Target \(y_0+g/16\) and an \(x\)-net of spacings comparable to \(g\) in each such child.
\end{itemize}
Use target spacings between \(g/2\) and \(2g\) with margins at least \(g/5\) in the spaced directions. Perturbations of at most \(g/1000\) are allowed. The chosen sites stay at least \(g/10\) from the edges of the relevant faces and at distances of order at least \(g\) from other requests at this level, including true contact ends. In particular, top attachments stay above the intended child and in the correct strip.

Every support point reaches an attachment by support travel \(O(g)\), including points over gaps between rows. To move between successive vertical strips at given \(y,z\), use a horizontal strip belonging to an endpoint in the nearest child row in \(y,z\). Every child has such an end. The adjustments within the vertical strips and the crossing cost \(O(s)\). Thus neighboring child positions communicate along the support in \(O(s)\), with access to each child by a wall path. The support has diameter \(O(S)\).

\subsection{Making the requested sites accessible}\label{sec:lift}

Until now the face of a block has been a list of sites with nominal positions. We must expose each requested one without disturbing connections made earlier. Set \(h_i=S_i^{.9602}\). Then \(g_i=o(h_i)\), \(h_i=o(g_{i+1})\) and \(h_i=o(R_i)\). A future contact end passing upward through the top gap of a level-\(i\) block clears all \(x\)-gaps, horizontal bands and top child boundaries by at least \(5h_i\), by the exclusions of Section~\ref{sec:records}. For a future top support socket we impose these same \(5h_i\) clearances on every earlier ascent.

We check that the support targets permit such choices. At level \(j\), use a window of width \(g_j/2000\) about each target coordinate. In \(x\), the gaps and boundaries at level \(i<j\), enlarged by \(5h_i\), remove total length at most \(C(1+g_j/S_{i-1})h_i\) by the spacing of the child intervals. This sums to \(o(g_j)\) since \(h_{j-1}=o(g_j)\) and \(\sum_i h_i/S_{i-1}=o(1)\). Fix an allowed \(x\) and work down the top layers in \(y\). The same boundary estimate applies. At level \(i\) the window meets \(O(1+g_j/S_i)\) parents. In a length \(u\) of one such parent the additional cost of horizontal bands is \(O(h_i(1+u/R_i))\) by separation. Summing over the levels gives another \(o(g_j)\), since \(\sum_i h_i/R_i=o(1)\). For side sockets choose \(y,z\) avoiding earlier gaps and boundaries by the same interval count. The side walls are flush and require no lifting.

Within a bottom box arbitrary continuous positions are allowed. Each level uses \(O((1+S_0/g_i)^2)\) support sockets there. For \(g_i\le S_0\) the sum is \(O(S_0^2)\). Once \(g_i>S_0\), a top request lies in a horizontal band which later requests through that parent avoid with clearance \(5h_i>S_0\). Each side of a bottom box can first abut an internal \(x\)-gap only once. There are thus only boundedly many further uses. Allocate unused sockets of the support reserve in increasing level order. Make each choice using only the parent data and its descendants, with fixed tie breaking. Higher requests never reassign a lower socket.

With the requests known, map the graph from below up. A site passing through the top gap at level \(i\) has reached the top of the appropriate child at height \(S_i-g'\), \(g_i\le g'\le2g_i\). On that child's whole map add to the vertical coordinate
\[
 g'\big(1-\|u-u_*\|_\infty/h_i\big)_+
\]
at image \(u\), with \(u_*\) the site in question. The shifted part stays inside the parent and clear of the occupied strips. The centers of these changes are separated by more than \(4h_i\). For requests from the same higher level use contact separation and the net spacings there, since \(g_{i+1}\gg h_i\). For different levels, the higher request avoids the horizontal band of the lower one, including when the lower request is a support site. Thus these displacements together cost \(O(g_i/h_i)\) in Lipschitz constant.

At the level of actual use snap contact sites tangentially to multiples of \(2M_0 T_i\) and support sockets to the tangential cell-center coordinates. Taper each shift to zero on the child at maximum distance \(g_i/10000\). These shifts are \(O(M_0T_i)\), with disjoint neighborhoods, and preserve the corresponding wall. Their margins keep them in the child. Top snaps are within bands avoided by future lifts, and side snaps have both the vertical margin from the top and the horizontal separation from future requests. The two outer bottom corners stay fixed. The summed costs
\[
 \sum_i O(g_i/h_i+M_0T_i/g_i)=o(1)
\]
bound the relative changes of distance within pieces. Indeed adding a map of Lipschitz constant \(u<1\) to the identity bounds distance ratios between \(1-u\) and \(1+u\). The levels increase along any ascending chain, including through insertions of earlier beads. The ultimate distortion factors are therefore bounded above and away from zero.

\subsection{A common length for every skeleton edge}\label{sec:routing}

We use two geometric results of \cite{Net}, stated here in the forms needed. All coordinate bounds use maximum norm. The first is a prescribed version of a graph placement estimate. For related growth embeddings see Krauthgamer and Lee \cite[Theorems~5.3 and 5.8]{routes:KL} and Bernshteyn and Yu \cite[Theorem~5.7]{routes:BY}. The displacement control lets us keep a whole component near a chosen route.

\begin{lemma}[{\cite[theorem \emph{Placement with prescribed images}]{Net}}]\label{lem:motion}
Suppose a finite, possibly disconnected graph satisfies \(|B(x,r)|\le C(1+r)^q\) at every vertex \(x\) and every \(r\ge0\), with \(0\le q<z<3\). Fix \(c_0>0\), \(0<a<1\), \(0<\epsilon<1-a\) with \(az>q\) and \(3(1-\epsilon-a)>z(1-a)\). For sufficiently large \(R\), assume size at most \(R^z\) and a map into \(\R^3\) with edge steps at most \(c_0/2\) whose marked images are mutually separated by at least \((10+4c_0)R\). There is a map fixing those images, moving each point by at most \(R\), with steps at most \(c_0\) and at most a bounded number of images in each unit cube. The bound and threshold depend only on the fixed parameters and \(C\).
\end{lemma}

\begin{lemma}[{\cite[theorem \emph{Equal routing in three dimensions}]{Net}}]\label{lem:routing}
Let a finite simple graph of maximum degree at most six have an integer placement in \(\Z^3\) of edge steps at most \(A\) and fibers of cardinality at most \(B\), with \(A,B\) positive integers. For every even integer \(m\ge32(B(100A+1)^3+1)\), the exact \(40Am\)-subdivision is isomorphic to an induced nearest-neighbor subgraph of \(\Z^3\).
\end{lemma}

Here we apply the lemmas to a collection of disjoint skeletons in one parent. Each skeleton uses a core from Lemma~\ref{lem:thin} of span at least \(1000W\), \(W=S/L\), with the two extensions of Section~\ref{sec:moments}. The outside vertices of the extensions are called marks. They have degree one. We will add leads from these marks to the contact ends.

Work in units \(2M_0T\). Each mark is directly above its snapped contact site at height \(z_0+2M_0T\) in the original coordinates. Start with a polygonal guide from one mark upwards to height \(z_0+g/3\), along \(x\) to the center of the first internal \(x\)-gap, then inside that gap to the height and \(y\) for the second end. Return along its strip and down to its mark. See Figure~\ref{fig:construction}A. Parametrize proportionally to length and place each vertex at parameter
\[
 \min\big(1,\dist(v,v_1)/\dist(v_1,v_2)\big)
\]
for the two marks \(v_1,v_2\) in skeleton distance. The guide length is at most \(10S\) in original units, so the step bound in coarse units is at most \(1/100\).

Adding two paths preserves the \(2.65\) ball exponent since each attaches at a single terminal. The total size is at most \(CS^{.018}W^{2.6}\le W^{2.634}\) by \(W\ge S^{.6}\) and \(\ell=O(1+\log S)\). Use Lemma~\ref{lem:motion} with
\[
 q=2.65,\quad z=2.9,\quad a=.96,\quad \epsilon=.001,\quad
 c_0=1/16,\quad R=W^{.92}.
\]
Indeed \(az=2.784>q\), \(.117>.116\), and \(.92\cdot2.9>2.634\). Also \(2M_0TR=O(M_0 S^{.952})=o(g)\), while original mark separations are of order at least \(R_i\). The occupancy constant is independent of \(M_0\).

Round down, keeping the integer marks. Near a stem we must prevent an excursion below the mark's plane. For vertices whose guide point is on the first or last \(g/10\) of its vertical stem measured from the mark, reflect heights below the corresponding mark height up across that plane. Introduce the cutoff using the guide parameter at the end adjacent to that mark. In a neighborhood of the cutoff no height changes, by the \(o(g)\) displacement and bounded step along the guide. Elsewhere reflection into a half-space does not increase steps. Only images within \(o(g)\) of a mark move, with the different such regions disjoint. This gives integer bounds \(A_0=2,B_0=O(1)\) for steps and fibers. Near a mark all images are now on or above its plane. Indeed any guide portion close to this location and height must be on its stem, by the \(y\)-separation, distance from the vertical gap and height of the horizontal portions.

Choose \(M_0\) a power of two meeting Lemma~\ref{lem:routing} for \(A_0,B_0\). Apply its construction in units of \(T\), with \(m=M_0\). We record the features of the proof in \cite[theorem \emph{Equal routing in three dimensions}]{Net} needed to attach the leads. Before doubling coordinates the anchors are
\[
 M_0 f(v)+(8c(v),0,0),
\]
where \(f\) is the integer placement and the colors range from zero to \(B_0(100A_0+1)^3-1\), with different colors for different vertices within \(50A_0\) in \(f\)-distance. Precolor the separated marks zero, then use the greedy coloring. Each incident route starts in the anchor's \(x\)-interval \([-2,3]\) relative to it, goes up within that interval, and has its horizontal bends at least \(M_0\) above the higher initial port height. A port can start at most one step below its anchor. Assign the upward port to the unique edge at each mark. The initial portions of other routes near the mark have disjoint \(x\)-intervals from its own. Any route reaching the vertical column just below the mark within the proposed lead length must have anchors within the near-color range, by the length \(20A_0M_0\) before doubling. These anchors are on or above the folded plane, so their bends pass strictly above it. The mark's own route leaves upwards. Thus after doubling and inserting midpoints, the downward column is free for a straight lead of \(2M_0\) mesh steps.

Every edge is now a path of exactly \(40A_0M_0\) mesh steps, with mutually private interiors. All positions are within \(O(M_0T)\) of the corresponding placed ends of an edge. The margins at the turns, in the first vertical gap and around the snapped sites keep full incident cell neighborhoods inside the strips, except on the wall at the last step of each lead. In particular all route junctions off the walls have the incident cells needed below.

\subsection{Inserting the beads}\label{sec:insert}

Replace a mesh step by 128 earlier cubes of side \(L\) in series. Orient each cube so its designated bottom edge points along the step, allowing reflections. In each of the 128 consecutive intervals of length \(L\), shrink the cube for placement by the factor \((L-4)/L\). Leave two units at each end and offset its port edge by two units in each transverse direction into a chosen adjacent octant. At each mesh vertex choose distinct incident octants for the rays of the route system. Greedy choice works since each ray has four choices and at most three rays meet. Retain the choice to the midpoint of a mesh step and use the choice from its other end on the remaining half. Successive ports have bounded distance even at the change of transverse signs. Distinct steps have separated boxes. Near a common endpoint the chosen octants separate them, and away from intersections the transverse thickness is at most \(L+2\ll T\).

A skeleton edge uses exactly
\begin{equation}\label{eq:p}
 p=128\cdot40 A_0M_0
\end{equation}
beads and \(b\) single logical edges distributed among the joins between and around them. Include a vertex at each mesh junction. Allow at least two logical edges on each incident side of a junction needing a return, and at least one at all other joins. Put the excess at joins in a fixed order. These requirements fit for large \(S_0\) since \(b\to\infty\). For each lead use \(128\cdot2M_0\) beads and a fixed bounded number of logical edges with the same junction convention. Put the interior join sites on the mesh line with bounded steps to their ports, outside all closed bead boxes. At a wall place them at least a unit from the wall except for the true socket itself.

Choose the required corner deficit \(\delta_{\rm p}>0\) so small that \(p\delta_{\rm p}\le\xi\) and \(512M_0\delta_{\rm p}\le1/4\). If each earlier isolated cube has squared corner transmission of mean at least \(1-\delta_{\rm p}\), the product \(U\) of \(p\) independent such transmissions satisfies \(\E U^2\ge1-\xi\). The two leads together have mean squared transmission at least \(1-512M_0\delta_{\rm p}-j_{\rm out}/t\ge1/2\), where \(j_{\rm out}\) counts their short logical edges. Here independence concerns fresh copies, including when they use the same deterministic graph. These are estimates in mean over bonds.

Fix abstract labels for the chains, the indices of their joins and all return sites. At every mesh junction off the wall, including bends and skeleton vertices, use a fresh degree-two site on a designated incident join to start one return to the support. Choose the incidence before placing the skeleton. The counts, bead types, incidences and indices in each abstract chain are independent of how it is routed.

\subsection{Returns and padding}\label{sec:padding}

Use an octant left unused by the incident rays. The return runs diagonally from the mesh vertex to the center of that cell in \(T/2\) steps of maximum norm one, placing its starting site at the mesh vertex. Distinct returns to a cell center come from different corners. The normal paths from the walls also have length \(T/2\). Give all these paths private interior vertices. They may pass through the image of the support, with one incidence at the center as their only graph connection to it.

For each interior path index \(d\), measured from the mesh vertex or wall, put \(a_d=2^{v_2(d)}\), the largest dyadic divisor of \(d\). Attach by one edge a pendant cubic grid box with \(a_d\) sites per side, using a corner and replacing every grid point by an eight-cycle with separate sites for incidences. Such a pad has diameter \(O(a_d)\), and balls about any of its vertices contain at least \(c\min(r,a_d)^3\) sites for \(r\ge1\), by lifting grid paths at bounded cost.

\begin{lemma}[Padded paths]\label{lem:pad}
Each padded path has \(O(T^3)\) vertices and diameter \(O(T)\). Its intrinsic balls at all centers contain at least \(cr^3\) vertices through radius \(T\).
\end{lemma}
\begin{proof}
Sum \(O((1+T/a)a^3)\) over dyadic \(a\le T\) for the size. The diameter follows from the pad diameters. From a path point and for \(16\le r\le T\) there is an interior multiple of a dyadic integer in \([r/16,r/8]\) within \(r/4\) steps. Its pad is large enough to supply the bound. From inside a pad either the path is within \(r/2\), or the pad diameter plus one is at least \(r/2\) and that pad suffices. Small radii cost a fixed change of constant.
\end{proof}

To place a pad put its corner at its attachment and map its axes along \(u,u+v,u+w\) scaled by \(1/1000\), where \(w\) is the unit vector along the path and \(u,v\) are orthonormal transverse directions. This invertible map has norm at most \(1/100\) in maximum norm. The pad lies within \(d/100\) of its attachment. Thus it stays off incident bead boxes across the octant boundary and off the child wall. Normal paths are transversely centered far from mesh edges. For a given path a unit cube at transverse distance \(d'\) meets only boundedly many pads. Each possible attachment is within \(C(1+d')\) longitudinally, since every axis points into the same transverse half-space with positive \(u\) component. For large \(d'\) each corresponding \(a_d\) is at least \(c d'\), so all such indices are multiples of a common dyadic integer comparable to \(d'\). For bounded \(d'\) the interval itself has bounded length. Invertibility bounds the occupancy within any one pad.

\subsection{Volume and multiplicity of the placement}\label{sec:size}

Each occupied mesh cell costs \(O(T^3)\) for support and paths since there are boundedly many incident mesh edges, returns and wall paths. Including the step cubes gives the same order with a factor linear in the preceding bound on number of sites per unit volume, using \(b\ll L\). The strips have total volume at most
\begin{equation}\label{eq:extra}
 C\big(S^3 g/s+S^{.018} S^2g\big)
 \le C S^3 S^{-.02}.
\end{equation}
Here the first term counts the \(x\)-gaps and the second uses one horizontal strip per endpoint. The two bottom sizes have 15 logical vertices per unit volume. Assuming at most 30 on average for earlier cubes, \eqref{eq:extra} summed over ground levels gives at most \(15+C\sum_i S_i^{-.02}\le30\) per unit volume for the parent. Indeed the boxes at each one level have disjoint interiors. This proves the bound by induction. The ground bottom blocks occupy \(1-o(1)\) of the box volume, and the logical vertices outside them are \(o(S^3)\), uniformly in depth. They also account for only \(o(1)\) of the physical vertices, including the subdivision sites outside the bottom blocks. Every additional edge has at least one new endpoint, degrees are bounded, and each ground bottom block of side \(S_0\) contains at least \(DS_0^3\) physical sites.

The graph is simple and connected by the private joins, support and wall paths. Every added incidence uses a separate socket or cycle site, leaving degree at most three. At a single level outside the recursive pieces the number of vertices per unit cube is \(O(1+b)\). This follows from the pad bound, the solid grids, the bounded number of paths per cell and the \(O(b)\) multiplicity allowed at a join. We explain why the bound does not accumulate over levels.

Count a wall socket with its child and a bead port with its bead. At each recursive split the distinct child images and bead boxes are separated from one another by a numerical margin, and from the remaining material by such a margin. For the latter assertion the joins stay on mesh lines with their two-unit bead offsets, and the first interior points at wall attachments and leads stay a unit away from the wall. The solid support avoids mesh edges, while the diagonal returns use spare octants. A normal return and its padding stay near the cell axis. The lifts into a top gap take place away from occupied strips. These facts separate the recursive images even where nonrecursive material overlaps itself.

Within a branch of the recursion the accumulated losses of distance from the bead contractions are bounded in sum by
\[
 4/S_0^{1/4}+\sum_{i\ge0}4/S_i .
\]
Indeed entering a bead decreases the level by at least 1000 or ends at the small bottom size. Together with Section~\ref{sec:lift} this leaves a uniform positive fraction of every separation at the first split of two branches. A cube smaller than that separation follows just one recursive branch until it reaches nonrecursive material or a bottom box. Cover a unit cube by boundedly many such small cubes. A bottom box contributes at most \(15 S_0^3\) sites. All steps outside bottom boxes have bounded size and even inside them the length is \(O(S_0)\), including subsequent distortions. Flooring the coordinates now gives integer bounds
\begin{equation}\label{eq:AB}
 A=O(S_0),\qquad B=O(S_0^3+b)
\end{equation}
for edge steps and fibers, uniformly over \(D\), depth and all feasible records.

\section{Intrinsic distances and the physical graph}\label{sec:metric}

We show that the logical graph of side \(S\) has diameter at most \(D_0 S\), with \(D_0\) depending on \(S_0\). A point of a child reaches the support within \(D_0 s+O(g)\) steps by induction. A point inside a transmitting connection reaches it in \(C(D_0+1)T\) steps. Indeed each mesh step contains just 128 earlier cubes of diameter at most \(D_0 L\) and \(O(b)\) short edges, and each interior mesh junction has a return. From a true end take the first step to such a junction. Padded paths have diameter \(O(T)\). The support itself has diameter \(O(S)\). Thus
\[
 \diam G_{\rm logical}\le C S+2D_0s+C(D_0+1)T .
\]
Since \(s/S,T/S\) are uniformly small for large \(S_0\), this is at most \(D_0S\) for \(D_0\) sufficiently large, also covering the two bottom sizes.

For \(r\ge C_1s\) in a nonbottom cube, any center sees at least \(c\min(r,S)^3\) sites within \(r\), with \(C_1\) sufficiently large depending on \(D_0\) and the support geometry. Reach the support for \(O((D_0+1)s)\) steps. A child \(n\) coarse grid steps away costs at most \(C(n+1)s\) more to reach and \(D_0s\) to cover, by Section~\ref{sec:support}. Hence at least \(c\min(k,r/s)^3\) whole children fit, even starting near a corner, and each has at least \(cs^3\) sites.

First apply this estimate at a ground point, meaning any vertex of a current ground bottom block. If \(r<C_1s\), descend into its child at the same radius until the estimate applies or a bottom block is reached. At the stopping side \(a\), whenever there has been a descent, \(r\le C_1a\). Thus the last bound \(c\min(r,a)^3\) suffices, including at a bottom size by a fixed adjustment. All paths used stay in the smaller copy. In particular this proves a direct bound at every ground point of every bead considered by itself.

For other centers we give the remaining cases, keeping constants independent of the recursion depth.
\begin{itemize}
\item Support points have the solid estimate through \(g\). Beyond a fixed multiple of \(g\) reach a ground socket within half the radius, then use its bound inside a child up to \(C_1s\). A bounded ratio of intermediate radii is covered by monotonicity. For a point on a padded path use Lemma~\ref{lem:pad} through \(T\) and then the support estimate in the same way.
\item On a short join reach a bead port in \(O(b)\) steps. It is a ground point of that bead, giving the bound up to a fixed multiple of \(T=128L\) by the ground estimate with saturation at side \(L\). Small radii cost only a fixed factor as \(b\) depends on \(S_0\). For \(r\ge C_2(D_0+1)T\) on a wire reach the support within half the radius instead.
\item In a child for \(r<C_1s\), or in a bead for \(r<C_2(D_0+1)T\), pass to the ball inside that copy at the \emph{same} radius. If \(r\) exceeds the diameter there, the entire volume suffices since the radius is bounded by a fixed multiple of the side.
\end{itemize}
Every unchanged-radius passage goes to an earlier object. Only the terminating estimate incurs a constant. We obtain the cubic lower bound through the logical diameter. The upper bound also follows from \eqref{eq:AB}.

Take common positive integer bounds \(A,B\) in \eqref{eq:AB} and fix
\begin{equation}\label{eq:D}
 D=40A\cdot32\big(B(100A+1)^3+1\big),\qquad \beta=Dt .
\end{equation}
They can be chosen before selecting any of the graphs. Lemma~\ref{lem:routing} realizes exactly the physical graph used in the thermal argument. This time the upper bound follows from \((2r+1)^3\) in the ambient lattice. Logical distances multiply by \(D\). Every physical vertex is within \(D\) of a logical vertex and the physical diameter is at most \(D(d+2)\) for logical diameter \(d\). For \(3D\le r\le D(d+2)\) use the logical ball of radius \(\min(d,\lfloor(r-D)/D\rfloor)\ge r/(3D)\) about such a vertex. Smaller radii require only a fixed adjustment since \(D\) is fixed.

\section{Two conditional laws on the labelled ground}\label{sec:comparison}

Fix a depth and earlier beads satisfying the corner tolerance. Here \(\E\) includes the uniform design, the bonds and, for spin observables, the two replicas from the normalized Gibbs law of that design and disorder. No partition function weights the choice of design. We will test one list of contacts and then, in a different conditioning, one permutation.

\subsection{Deleting a line of weak paths}

Fix a labelled parent \(P\) at level \(i\). Remove all returns and wall paths added at \(P\) and those added by each successive ancestor at its own level. This uses just one parent per level. Never open an inserted bead. The removed paths have private interiors, and the pendant pads give constant factors by spin flip. The effective exponent \(g_a\) of a path of \(a\) logical edges satisfies
\[
 |g_a|\le\beta\min_{j\le D}|G_j|
             \prod_{D<j\le Da}|\tanh(\beta G_j)|,\qquad
 \E |g_a|\le C t\exp(-c(a-1)/t).
\]
The first bound uses the convexity of \(\atanh\) as in Section~\ref{sec:moments}. For the second, use the half-normal tail bound for the minimum and \(\E|\tanh(\beta G)|\le1-c/\beta\) by restricting to \(|G|\le1/\beta\).

At fixed design and disorder the derivative of the expectation of a two-replica test of modulus at most one in one such exponent is a covariance with the sum of two endpoint products. Its absolute value is at most four. The difference caused by deletion on retained spins is bounded by \(4\sum |g_a|\) at fixed disorder. Averaging over the fresh path bonds costs at most
\begin{equation}\label{eq:delete}
 z_i=Ct\sum_{\ell\ge i} S_\ell^3
       \exp(-c S_\ell^{.03}/t)\le C\exp(-S_i^{.02}).
\end{equation}
Indeed each level uses at most \(CS_\ell^3\) paths on this line, of length \(64L_\ell\). Use \eqref{eq:scales}, \(t=(\log S_0)^3\) and geometric growth of \(\log S_\ell\). The estimate allows a test depending on the design and common retained bonds. It is an averaged comparison, with no assertion of a small conditional error after observing the spins.

There is a common indexing of the remaining spins and bonds when one list or one permutation in \(P\) moves. Earlier support attachments inside the children and those off the line cannot change, by the allocation order in Section~\ref{sec:lift}. On the line the supports now detach, contributing constants that cancel in the normalized law. The abstract chains of all contacts have fixed numbers and types of beads, join lengths and labelled incidences except for the list being varied, if any. Lifts and the final routing only change coordinates. Thus we may freeze the disorder by common abstract edge and subdivision indices, with the tested contacts themselves set aside when varying a list. We do not freeze locations of changing supports.

\subsection{A test of a group pair}

For a block \(A\) let
\[
 r_A=\frac{\sum_{x\in\text{free face of } A}q_x}
            {|\text{nominal face of } A|}.
\]
For a group of children take the arithmetic average of their \(r_A\)'s. This is the free sum divided by the combined nominal count, since children have equal nominal counts.

\begin{lemma}[Cancellation bound]\label{lem:pair}
For any two distinct groups \(A,B\) at a split of the words in \(P\),
\[
 \E(r_A r_B)_-\le e_i=C(\log S_i)^{-1/2}.
\]
\end{lemma}
\begin{proof}
Freeze all permutations and all lists except the \(M\) indexed pairs for \(A,B\). The two unions \(I,J\) of child free faces are determined from below. The remaining law on any nonempty fiber consists of \(M\) independent uniform draws from \(I\times J\) with replacement, conditioned on feasibility. This follows because every ordered list has the same mass before conditioning.

The new bands must also preserve the eligibility of frozen higher endpoints in \(P\). The next 49 ancestors can contribute at most \(49 S_i^{.0099\cdot1.002^{49}}\le49S_i^{.012}\) such endpoints. All levels \(\ell\ge i+50\) together can contribute at most one. Indeed \(R_\ell>S_i\) since \(.975\cdot1.001^{50}>1\). Two uses at the same level would violate local separation in the common child containing \(P\). At different levels the later use would have to pass the earlier exclusion band in that child. All higher endpoint positions and boundary tests are fixed. The only possible change in their eligibility is due to the new bands.

Including the other ends in \(P\), conflicts among fresh draws and the new boundary tests, the failure probability is at most
\begin{equation}\label{eq:tv}
 C M(1+S^{.012}+M)R_i/s\le C S^{-.007}.
\end{equation}
Here each interval costs \(O(R_i/s)\) even on free faces by \eqref{eq:f}. Use \(M\le S^{.0033}\) and \(.0033+.012+.975-1/1.002<-.007\). This bounds the total variation cost of conditioning.

After deletion, setting aside the \(M\) contacts gives the common independent base law just described. Summing their interiors gives exactly the scores in Lemma~\ref{lem:contacts}, with moments \eqref{eq:strength}. Repeated sites in the unrestricted comparison also define valid spin scores, whether or not they admit a routing. The ratios of free to nominal sizes are fixed numbers in \([0,1]\), so \((r_A r_B)_-\le(R_I R_J)_-\). The test is fixed as a function of the replicas throughout this replacement. Apply the lemma, add \eqref{eq:tv} and \eqref{eq:delete}, and use
\[
 \log M\ge\frac{.001}{8\cdot1.002}\log S_i,\qquad
 D_{\rm Ch}(v)\le C(\log S_i)^{-1/2}.
\]
This proves the bound in the original law.
\end{proof}

\subsection{A test of the permutation}

Now fix \emph{all} lists, including the precise addresses of higher endpoints, and all permutations except the one from the children of \(P\) to its positions. Fix also which positions are occupied by which children containing endpoints from strictly higher levels. Let \(h\) be the number of these children. All occupy top positions. Each ancestor reaches \(P\) through a single one of its children. The endpoint bound per child and the preceding argument for distant levels give
\begin{equation}\label{eq:h}
 h\le h_i^*:=1+\sum_{\ell=i+1}^{i+49}12k_\ell^{3/8}
 \le1+C S_i^{.0005}=o(k^2),
\end{equation}
since \(.0011(3/8)1.002^{49}<.0005\).

Every permutation of the remaining labels onto the remaining positions has conditional probability \(1/(k^3-h)!\). Indeed all descendant tests are internal to labelled children. At \(P\) the local endpoint coordinates, exclusions and boundary tests are unchanged. Each higher endpoint in \(P\) has its child fixed, and sees the same local bands in that child. All higher used sites therefore keep their positions and eligibility, successively up the ancestor line. The unused free faces may change. No test of their sizes is part of feasibility.

Let \(X\) consist of all labelled ground bottom overlap spins. In the deleted model, conditional also on the common retained bonds, \(X\) has the same law under each completion by the abstract indexing above. Thus even after fixing \(X\) in this model the remaining permutation is uniform. Write \(\bar r_P\) for the mean of the \(k^3\) child values. In the original joint law we obtain
\begin{align}
 \E|r_P-\bar r_P|&\le a_i=C(1/k+h_i^*/k^2+f_i+z_i),\label{eq:surface}\\
 \left|\E\big[Z(d_{\rm corner}-\av_A d_A)\big]\right|
 &\le b_i=C(h_i^*/k^3+z_i).\label{eq:corner}
\end{align}
Here \(d_A\) is a function of the fixed labelled data and \(X\) for each child, \(d_{\rm corner}\) its value for the child in a designated bottom corner, and \(Z\) any similarly fixed function. Require \(|d_A|,|Z|\le1\).

To prove \eqref{eq:surface} first work at fixed \(X\) after deletion. Before new exclusions the top average samples \(k^2-h\) unforced values without replacement from the \(k^3-h\) remaining ones. Its unforced sample mean has variance at most \(1/(k^2-h)\), since two distinct draws have covariance minus the population variance divided by \(k^3-h-1\). Restoring the forced entries changes the bias relative to the whole population by at most \(2h/k^2\). Thinning costs at most \(f_i\) because the denominator stays nominal. For \eqref{eq:corner} the position is outside the top layer. Its conditional mean is exactly the unforced mean, within \(2h/k^3\) of the whole mean, including after multiplication by \(Z\). Restore the paths at cost \(O(z_i)\) for either test. One may select \(P\) itself by strictly higher permutations, in particular as a cube on the chain to a specified bottom corner. Such selection was fixed before the tested permutation was exposed.

\section{Choosing one graph and two ports}\label{sec:bulk}

\begin{proof}[Completion of the proof of Theorem~\ref{th:finite}]
Take the expectation of \eqref{eq:split} at each split of the word labels. Lemma~\ref{lem:pair} applies separately to every pair of groups. Telescoping through twelve equal subdivisions gives
\[
 \E|\bar r_P|\ge\av_{A\text{ child of }P}\E|r_A|-12\sqrt{2e_i}.
\]
The test of the permutation gives a separate estimate \eqref{eq:surface} in the same joint law. There is no need to preserve either test's conditioning when doing the other.

Write \(Z_*\) for the average of the majority signs \(Z_B\) over the ground bottom blocks and \(r_{\rm top}\) for the final face value. At the bottom use \eqref{eq:bottom} on the sampling fraction \(1/9\). Comparing signed means, then comparing absolute values, gives
\begin{align*}
 \E|r_{\rm top}-Z_*|&\le C/t+\sum_i a_i,\\
 \E|r_{\rm top}|&\ge1-C/t-\sum_i(a_i+12\sqrt{2e_i}).
\end{align*}
At each level we average errors over equal-size groups of descendants. All sums are \(o(1)\) as \(S_0\) increases, uniformly in depth, since \(k_i\ge S_i^{.001/1.002}\) and \(\sum_i(\log S_i)^{-1/4}\) is bounded by a geometric sum tending to zero. In particular \(\E|Z_*|\ge1-o(1)\).

All ground bottom blocks have identical physical sizes. Their combined overlap mean differs from \(Z_*\) by \(O(1/t)\) in expected absolute value by \eqref{eq:bottom}. Including the remaining physical sites changes that mean by at most twice their fraction, \(o(1)\) by Section~\ref{sec:size}. Thus \(\E(1-R_V^2)=o(1)\) since \(1-x^2\le2(1-|x|)\) on \([-1,1]\).

Set \(Z=\operatorname{sgn}(Z_*)\) with ties at \(+1\). In \eqref{eq:corner} let \(d_A\) be the average of the labelled bottom majorities in child \(A\). Both these values and \(Z\) are fixed at fixed labelled spins. Their child average is the corresponding mean for the parent. Telescope \eqref{eq:corner} down each of the two spatial bottom corner chains to get
\[
 \E[Z Z_{\rm corner\ block}]\ge\E|Z_*|-\sum_i b_i=1-o(1).
\]
No independence of successive choices is required. Choose a uniform socket from its designated reserved pool in each corner block, independently of bonds and spins. The expected deficit of agreement with \(Z\) is \(o(1)\) at either site by \eqref{eq:bottom}. For the resulting ports \(u,v\) use \(1-q_u q_v\le(1-Zq_u)+(1-Zq_v)\). Their positions can be assigned at the required corners, since the sockets were unused and changing their bottom placement does not affect the abstract graph. Both have degree two.

At fixed design and port choices the two deficits after averaging bonds and replicas are \(1-Q(G)\) and \(1-\E\ang{\sigma_u\sigma_v}^2\), both nonnegative. The bounds also apply to either bottom-only graph with empty level sums and two disjoint pools. We can take \(S_0\) so large that their expected sum over choices is at most \(\min(\eta,\delta_{\rm p})\), uniformly over depth and earlier admissible beads. Thus one deterministic choice meets both requirements.

To spell out the order, first fix the uniform skeleton constants and the bounds for coarse placement, then \(M_0,p,\delta_{\rm p}\). Take \(S_0\) sufficiently large, then use the uniform bounds \eqref{eq:AB} to fix \(D,\beta\) by \eqref{eq:D}. Select the two bottom graphs first. At each succeeding side choose all ground levels anew, using only the previously chosen graphs as inserted beads. The corner estimate in isolation is exactly what Section~\ref{sec:insert} requires, since the returns are removed for the contact test. This closes the induction at one fixed temperature. The number of bottom blocks diverges, so a subsequence has strictly increasing sizes. The geometric conclusions follow from Section~\ref{sec:metric}.
\end{proof}

\appendix
\section{Thin skeletons with composite edges}\label{sec:skeleton}

We prove Lemma~\ref{lem:thin}. We adapt the amplification and separation arguments of \cite[section \emph{A physical amplification step}]{Net} to the law \eqref{eq:law}. All distances and sizes here count skeleton edges and sites, irrespective of their subsequent expansion. Each edge has a fresh copy of \(\trans\). Two issues arise even when \(\E U^2\) is close to one. A single edge must have small disagreement in an arbitrary independent environment, and a long arm includes a product of many \(U\)'s. We check both estimates uniformly before selecting any placement scale.

\subsection{An edge in an arbitrary environment}

Put \(K_0=H_0\log H_0\) and take \(\beta\ge2K_0\). Recall \(Z=\beta\min_{j\le n_0}|G_j|\) from Section~\ref{sec:moments}. Given the minimum \(Z=z\le K_0\) and its index, each remaining \(\beta|G_j|\) has density at most \(2/\beta\) above \(z\), since its unconditioned survival there at \(z\) is at least \(1-\sqrt{2/\pi}/2\). The conditional expected sum of \(e^{-2(\beta|G_j|-z)}\) over these indices is at most \(1/H_0\). Except with probability
\[
 e^{-c K_0/H_0}+1/H_0+\xi e^{2K_0},
\]
we have \(Z\le K_0\), the sum is at most one, and \(1-|U|\le e^{-2K_0}\). Summing the deficits in the product gives \(1-|\trans|\le5e^{-2Z}\), whence
\[
 Z-\tfrac12\log5\le|\atanh\trans|\le Z .
\]
For any \(u\in\R\), the window \(|u+\atanh\trans|\le\sqrt{H_0}\) therefore confines \(Z\) to an interval of length at most \(2\sqrt{H_0}+\frac12\log5\) on this event. By the density bound \(1/H_0\), and exponential decay of \(\sech^2\) outside the window, we can make
\[
 \omega:=\tfrac12\sup_u\E\sech^2(u+\atanh\trans)
\]
arbitrarily small by taking \(H_0\) large, \(\xi\le e^{-4K_0}\), then \(t\) large. If the correlation with the edge absent is \(\tanh u\), after insertion it equals \(\tanh(u+\atanh\trans)\). Thus the probability of disagreement of the two overlap spins averaged over the fresh edge is at most \(\omega\).

\subsection{The ideal block}

Put \(\lambda=509/500,\ \rho=(9/2)/700,\ x_*=16/5\). Use the following comparison \cite[lemma \emph{Three-branch comparison}]{Net}, based on the certified three-branch family of Pei \cite[Definition~6.6 and Appendix~B.4, (F1)--(F4)]{Diamond}. There is a concave magnitude distribution function \(F\) on \([0,\infty)\) with \(F(0)=0,F(x_*)=1\) and finite \(f=F'(0+)\). Suppose a symmetric variable \(Y\) satisfies
\begin{equation}\label{eq:conc}
 \Prob(Y\in E)\le v+(1-v)F(z/u)
\end{equation}
for every Borel set of length \(2z\), with \(u>0\), \(0<v\le\rho\). The sum of three independent signed minima of pairs of independent copies satisfies \eqref{eq:conc} with \((\lambda u,v/\lambda)\). The signed minimum is
\[
 S(x,y)=\operatorname{sgn}(xy)\min(|x|,|y|)
       =\tfrac12(|x+y|-|x-y|).
\]
The comparison includes laws with atoms.

Fix \(\delta=\rho/8,\ \kappa=\sqrt{2/\pi}e^{-1/2}\), and \(H\ge1\) with \(e^{-\kappa H}\le\delta\). Set \(u_0=1/(2x_*)\), \(K=\rho+2Hf/u_0\). A diamond of depth \(k\) replaces each edge by three parallel two-edge branches at each of \(k\) rounds \cite[\S II]{CE}. Concatenate \(s_*=\lfloor\delta\lambda^k/(8K)\rfloor\) such diamonds in series. This fixed block has span \(P\), width \(b_*\) across each layer cut and \(N\) edges with
\[
 P=s_*2^k,\qquad b_*=3^k,\qquad N=s_*6^k=b_*P.
\]
Take \(k\) large enough that \(s_*\ge1\) and \(N<P^{p_0}\) for \(p_0=2.6\), possible since \(\log_P N\to1+\log3/\log(2\lambda)<2.6\).

We construct wires \(W_h\) of span at least \(P^h\). Set \(H_0=mC_0\) for integers \(C_0,m\) to be chosen. For \(n=mn_0\) we have \(w=\beta/n\in[C_0,2C_0]\). The inductive requirement for the isolated terminal transmission \(t_h\) is
\begin{equation}\label{eq:strong}
 \Prob(|X_h|<H)\le\delta,\qquad X_h=\atanh(t_h)/w.
\end{equation}
At each block edge put an independent \(W_{h-1}\) in series with \(m\) additional skeleton edges, at least two on each side. This entire chain is a leaf. It contains \(n\) fresh normals and \(m\) additional \(U\)'s.

In the ideal calculation a leaf has magnitude \(\min(|X_{h-1}|,Z')\) with \(Z'=n\min_{j\le n}|G_j|\). Use the product of the child sign, the fresh Gaussian signs and the \(m\) bead signs, assigning a sign to zero arbitrarily before multiplication. A fresh sign is fair independently of all magnitudes. The density of \(Z'\) is at most one and \(\Prob(Z'>a)\le e^{-\kappa a}\) for \(0\le a\le n\). For \(n\ge H\) the magnitude equals \(Z'\) except with probability \(2\delta\) or less. Hence the ideal leaf puts at most \(\min(1,z+2\delta)\) mass on a set of length \(2z\). This implies \eqref{eq:conc} at \((u_0,\rho)\), since \(F(z/u_0)\ge\min(2z,1)\) by concavity.

Apply the comparison \(k\) times and use \(F(a)\le fa\). In ideal series and parallel evaluation, using signed minimum and addition respectively, each diamond has magnitude below \(2H\) with probability at most \(K\lambda^{-k}\). The concatenation thus fails at \(2H\) with probability at most \(\delta/8\). This argument remains valid after multiplying leaves by any fixed signs independent of leaf disorder.

\subsection{Finite temperature and separate incidences}

Give each internal block vertex a separate path, called a fan, with one site per incident edge. At the extremes allow such a fan with an extra terminal site, or a connected simple subcubic graph called a chamber. A chamber has a set \(U_{\rm free}\) of sites of degree at most two with isolated \(\E\ang{R_{U_{\rm free}}^2}\ge1-\epsilon_*\). Require any fixed spacing condition including distinctness which holds with probability at least \(1/2\) on \(b_*+1\) independent uniform draws from this set. Sample tuples independently conditioned on the respective events. Reserve one site as the outgoing terminal and use the others for the arms of the leaves. In either case all attachments are distinct and the graph stays simple and subcubic.

Choose a fixed \(B_c\ge H\) with \(Ne^{-\kappa B_c}\le\delta/8\), and take \(n\ge B_c\). Except with probability \(\delta/8\) all \(Z'\)'s are at most \(B_c\). Each leaf has \(\E\sum_{j\le n}\exp(-2n|G_j|)\le1\) by the density bound. With additional cost \(\delta/8\) all such sums are at most \(8N/\delta\). Also require in every leaf
\[
 \sum_{j\le m}\frac{1-|U_j|}{1+|U_j|}\le e^{-4C_0 B_c}.
\]
Since each term is at most \(1-U_j^2\), the cost is at most \(Nm\xi e^{4C_0B_c}\). Crucially only \(m\) terms enter, independently of \(D\).

For exponents of magnitudes \(z_j\) in series the resulting magnitude \(z\) obeys \(z\le\min_j z_j\) and \(e^{-2z}\le\sum_j e^{-2z_j}\), by iteration of \((a+b)/(1+ab)\le a+b\) for the two exponentials. In a leaf divide the sum by \(e^{-2w|Y|}\), where \(Y\) is its ideal value. The child contributes at most one, and the \(U_j\)'s together at most one since \(w\le2C_0\). The Gaussian terms are at most \(e^{2B_c}\sum_j e^{-2n|G_j|}\) since \(w\ge1\) and \(n|G_j|\ge|Y|\). Thus the actual normalized exponent has magnitude at most \(B_c\) and differs from \(Y\) by at most
\[
 \frac{\log(2+e^{2B_c}8N/\delta)}{2C_0}.
\]
Signs agree whenever the actual result is nonzero. Each further binary series reduction differs from the signed minimum by at most \((\log 2)/(2C_0)\). The signed minimum is 1-Lipschitz in maximum norm by its linear pieces. Parallel addition sums errors. Choose \(C_0\) so large that \(N\) times the sum of the two error bounds is below \(H/2\), and \((1-\delta)\tanh^2(C_0H)\ge1/2\). If the relative signs within each fan and chamber were fixed independently of the leaves, the resulting rigid calculation would now give normalized magnitude at least \(3H/2\) outside the listed exceptions.

To compare, choose an anchor on each fan or chamber, using the outgoing terminal at either extreme. Given internal bonds, predict every incidence spin relative to its anchor by the more likely sign in isolation. For isolated correlation \(c\) this prediction errs with probability \((1-|c|)/2\le(1-c^2)/2\). Let \(e\) be the probability of any error in the isolated product law. Then
\[
 \E e\le2b_*\epsilon_*+C_{\rm block}(1-a_2).
\]
The first term uses the two chamber tuples including their anchors, with conditioning cost at most a factor two on each tuple separately. The second uses \(a_2^l\) for the expected squared correlation along a fixed fan path of length \(l\), covering fallback end fans as well.

Integrating the leaves tilts this product law by weights with ratio of largest to smallest at most \(\exp(4C_0NB_c)\) on the bounded-leaf event. Before tilting and conditional on no error, the anchor spins are independent fair signs by separate global flips. After tilting and that conditioning the terminal correlation therefore equals the rigid result with the predicted signs. The actual correlation differs by at most \(2\exp(4C_0NB_c)e\), also a valid bound if \(e=1\). Put
\[
 \Delta=\min_{C_0\le w\le2C_0}
    \big[\tanh(3wH/2)-\tanh(wH)\big]>0.
\]
Choose \(\epsilon_*>0\) small and then \(m\ge4\) large enough that the probability of an error of size \(\Delta\) on the bounded-leaf event is at most \(\delta/8\) by Markov, since \(1-a_2\le2/H_0\). Increase \(m\) also to make \((2/H_0)\cosh^2(2C_0H)\le\delta\). Then a single skeleton edge satisfies \eqref{eq:strong} at height zero by its second moment. We may require \(m\) large enough for any fixed small \(\omega\) needed below, then choose \(\xi\le\min(1/H_0,e^{-4K_0})\) so the bead cost is at most \(\delta/8\), finally increasing the threshold on \(t\).

The five costs from the ideal estimate, cap, Gaussian sums, bead factors and prediction errors add to at most \(5\delta/8\). Averaging over the feasible tuples gives a deterministic choice satisfying \eqref{eq:strong}. In particular \(\E t_h^2\ge1/2\). If the chambers have size at most \(3P^{p_0h}\), the sizes \(V_h\) satisfy
\[
 V_h\le NV_{h-1}+6P^{p_0h}+O(1),\qquad V_h\le C_1P^{p_0h},
\]
since \(N<P^{p_0}\). The constant can be chosen before the particular chamber sizes. Assign each fan or end chamber at layer \(j\) the constant label \(jP^{h-1}\), and each arm its adjacent layer label. Within a child interpolate the labels by truncated distance from its first terminal. Every edge changes the label by at most one, proving terminal distance at least \(P^h\).

\subsection{End chambers and separation}\label{sec:auxiliary}

The fixed path fans suffice for a bounded number of initial heights. To control balls near the ends at later heights, distribute the incidences over well-separated sites of a chamber. We detail the construction since these chambers themselves use earlier wires.

Choose \(0<\theta\le .001\) small and put
\[
 \nu=(1-4\theta)/p_0,\qquad
 q_0=\frac{1+2\theta}{\nu}\big(3\theta+(1+2\theta)^9\big).
\]
Require \((1+2\theta)q_0<2.65\), possible since \(q_0\to p_0\). Start with a large fixed socket count \(l_0\) divisible by three. Recursively let \(l_i=m_i l_{i-1}\), with \(m_i=M_i=\lceil l_{i-1}^{\theta}\rceil\). At level zero use the subdivided expander with \(l_0\) sockets and \(5l_0/3\) sites, every edge carrying \(\trans\). By the edge bound \(\omega\) and the same minority count as in \eqref{eq:bottom}, its mean absolute socket overlap in any independent surrounding system is at least \(1-C\omega\).

At level \(i\) combine \(m_i\) equal children with \(M_i\) labelled contacts for each pair. For \(l=l_{i-1}\), each contact uses a supplied wire \(W_{\lceil\nu\log_P l\rceil}\) and the two extensions in Section~\ref{sec:moments}, with no outer leads. Its span is at least \(l^\nu\), size including extensions at most \(C l^{1-4\theta}+C(1+\log l)\), and the core has mean squared transmission at least \(1/2\). The extensions connect the wire to distinct sockets in the two children. A child supplies at most \(P_i'=(m_i-1)M_i\le4l^{2\theta}\) endpoints. The added size per original socket through all levels is at most
\[
 C\sum_{i\ge1}\big(l_{i-1}^{-2\theta}
       +l_{i-1}^{2\theta-1}(1+\log l_{i-1})\big)=o(1)
\]
as \(l_0\to\infty\), so a chamber at depth \(j\) has at most \(3l_j\) sites.

For each endpoint at level \(i\) reserve the entire unit containing the socket, a singleton for \(i\le10\) and a level-\((i-10)\) block thereafter. Require units reserved for distinct endpoints to be disjoint at the same level and require subsequent endpoints to avoid previously reserved sockets. More precisely, a new endpoint must be free and its unit must be different from those of other endpoints at this level. Previous smaller units inside it may already be reserved. With \(s_i'\) sockets per unit, \(s_i'/l\le l^{-8\theta}\) by \(l^{1+\theta}\le l_i\le l^{1+2\theta}\) and \(1-(1+\theta)^{-9}\ge8\theta\). Hence the newly lost fraction is at most \(4l^{-6\theta}\), summably small. This gives feasibility from below and at least half the sockets remain free at every stage.

Take all feasible lists at the desired depth uniformly. In a level-\((i-1)\) block there are at most \(1+\sum_{a=i}^{i+9}P_a'\le41l^{3\theta}\) ends from levels at least \(i\). Indeed each of the first ten levels uses at most its allowance from the containing child. Starting at \(i+10\), a reservation covers the whole level-\(i\) ancestor so there is at most one more use. Freeze all lists except those between one pair of children at level \(i\). Independent uniform draws on the two free sets fail feasibility only by sharing a level-\(i\) unit with a frozen endpoint of level at least \(i\) or with one another. The lower free sets already account for the other tests. The cost is at most \(C M_i(l^{3\theta}+M_i)s_i'/l\le C l^{-4\theta}\).

For each block average \(q\) over its remaining sockets with the original socket count as denominator. Applying Lemma~\ref{lem:contacts} with the rest of the system fixed costs at most
\[
 e_i'=D_{\rm Ch}(v_i)+CM_i^{-\gamma}+Cl^{-4\theta}
\]
for the expected negative part of a product of two child values, by \eqref{eq:strength} and the feasibility bound. The denominator change only decreases the negative part. By \eqref{eq:split}, merging and reserving cost at most \(\sqrt{2e_i'}+4l^{-6\theta}\) in expected absolute overlap. The sum can be made arbitrarily small uniformly in depth since \(\log l_i\) grows geometrically and \(\sqrt{D_{\rm Ch}(v_i)}\le C(\log l)^{-1/4}\). The actual free mean has at least the absolute magnitude of the value with original denominator. Using \(1-x^2\le2(1-|x|)\), first make \(C\omega\) sufficiently small for \(\epsilon_*\), then choose \(l_0\) large for all remaining losses. Averaging gives a deterministic chamber with the required isolated free overlap.

\subsection{Balls centered at free sockets}

For a chamber of depth \(j\), every ball of radius \(r\) centered at a free socket has size \(O((1+r)^{q_0})\) uniformly over the supplied wires. At other centers the same bound holds apart from the possible contribution of one wire. To see this for \(r\ge1\), take \(i\) minimal with \(l_{i-1}^\nu>2r\), continuing the sequence beyond \(j\). Then \(l=l_{i-1}\le C(1+r)^{(1+2\theta)/\nu}\), including \(i=1\) since \(l_0\) is fixed. If \(i>j\) count the whole chamber. Otherwise a path between distinct level-\((i-1)\) blocks would have to cross a whole contact of length greater than \(2r\). Thus the ball meets at most one such block. With none met it lies in one contact.

When a block is met, the rest of the ball can only meet contacts incident to it. At levels \(i\) through \(i+9\) each contact has size \(O(l^{(1+2\theta)^9})\) and their number is \(O(l^{3\theta})\) by the endpoint count. This gives the stated exponent. Later levels contribute at most one more contact. For a free center even this one is impossible since its reservation would contain the entire visited block. The extension paths of a possible exceptional contact add only \(O(1+r)\) sites. Each visited point on such a path lies within along-path distance \(r\) of one of its ends or of the center if on that path, by last entry along a shortest path. This leaves only the one wire.

\subsection{Closing the recursion and counting all centers}

Choose
\[
 \frac{p_0}{2.65}<u<\frac{p_0}{(1+2\theta)q_0}.
\]
For large height \(h\), take \(j\) maximal with \(l_j\le P^{p_0 h}\). Then \(l_j>P^{p_0 h/(1+2\theta)}\) and the required wire heights for \(i\le j\) are at most \((1-4\theta)h+1<h\). Thus two copies of this chamber are available for the ends of \(W_h\) and fit the size allowance. For \(b_*+1\) independent draws from the free sockets, the probability of any two within \(P^{uh}\) in the chamber is at most
\[
 C\binom{b_*+1}{2}\frac{(1+P^{uh})^{q_0}}{l_j}=o(1).
\]
This uses the free-center estimate, independent of any internal ball estimates for the supplied wires. Fix a common height threshold \(h_0\) above which the construction works with probability of feasible spacing at least \(1/2\), including the outgoing terminal. At positive heights below the threshold use the fixed path fans at both ends. The size recurrence, the contact and disagreement bounds, the chamber starting size and then the spacing threshold have all been fixed uniformly in \(D,t\) and the admissible law of \(U\). The choice of \(W_h\) at any particular law uses only earlier wires.

Finally fix \(r\ge1\) and take \(H'\ge h_0\) minimal with \(P^{uH'}>8r\) and \(P^{H'-1}>8r\), increasing \(h_0\) to include its endpoint if needed. At smaller heights the entire wire has size \(O((1+r)^{p_0/u})\) by minimality. At larger or equal heights an intrinsic radius-\(2r\) ball about a terminal stays in its end chamber by spacing. Its center there was free, so this costs \(O((1+r)^{q_0})\).

In a chamber, if a ball meets the exceptional wire and its exterior, join an outside point to each inside point through the center with total length at most \(2r\). The segment after last entry puts that part in the two intrinsic terminal balls just bounded. If the whole ball lies in the wire, pass it to the wire at unchanged radius. Shortest paths from its center stay inside the ball.

In a wire of height at least \(H'\) expand the recursion down to wires of height \(H'-1\), retaining these and all exposed end chambers as pieces. An internal fan and its arms form one connector. An arm at an extreme forms a connector on its own. They are bounded in size and number of attachments per connector. They are disjoint including their attachments because each child terminal takes one arm and each chamber has distinct sites for the arms and the outgoing terminal. In every piece distinct attachments are more than \(8r\) apart in intrinsic distance, by spacing or the stopped terminal distance. A ball can meet at most one connector, since a walk of length at most \(2r\) joining two of them would have to cross a piece between different attachments at its first transition to a different connector. If it meets one, last entry on walks from there through the center bounds the rest by intrinsic \(2r\)-balls at its attachments. These are controlled by the stopped sizes or the free-center estimate. If none is met, the ball lies in one piece. Use the stopped size or pass unchanged to the chamber.

Each passage of the full ball goes to a strictly earlier object at unchanged radius. Only the last estimate costs a constant. Since \(p_0/u,q_0<2.65\), this proves the bound at every center, with smaller radii automatic. Taking the least \(h\) with \(P^h\ge W\) gives size \(O(W^{2.6})\), and \eqref{eq:strong} gives the transmission asserted in Lemma~\ref{lem:thin}.\qed

\section*{AI assistance}
AI tools contributed to the proof development, literature searches, informal mathematical checks and drafting of this manuscript. The independent checks of the arguments were performed by AI agents. They do not constitute peer review or formal verification.

\end{document}